\documentclass{amsart}
\usepackage{amssymb,amsmath,microtype}

\newtheorem{Theo}{Theorem}
\newtheorem{Lem}[Theo]{Lemma}
\newtheorem{Prop}[Theo]{Proposition}

\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Nott}{\mathcal N}
\newcommand{\ord}{\operatorname{ord}_t}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\dd}{\partial_t}

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Random generation of open subgroups of the Nottingham group},
  pdfauthor={Yiftach Barnea, Sean B. Lynch, Jan-Christoph Schlage-Puchta, Matteo Vannacci}
}

\begin{document}

\title{Random generation of open subgroups of~the~Nottingham group}

\begin{abstract}
For every prime \(p\geq 5\), two independent Haar-random elements of the
Nottingham group over \(\Fp\) topologically generate an open subgroup almost
surely. The probabilistic step shows that, for any fixed infinite-order
element \(x\) and almost every \(y\), the subgroup generated by \(x,y\) has
elements of depths in at least three residue classes modulo \(p\). We obtain
this by passing from high powers of \(x\) to derivations of \(\Fp((t))\).
\end{abstract}

\author[Y. Barnea]{Yiftach Barnea}
\address[Y. Barnea]{Department of Mathematics,\newline
  \hspace*{\parindent}Royal Holloway, University of London, Egham, United Kingdom}

\author[S. B. Lynch]{Sean B. Lynch}
\address[S. B. Lynch]{School of Science\newline
  \hspace*{\parindent}Westlake University, Hangzhou, China}

\author[J. C. Schlage-Puchta]{Jan-Christoph Schlage-Puchta}
\address[J. C. Schlage-Puchta]{Institut f\"ur Mathematik,\newline
  \hspace*{\parindent}Universit\"at Rostock, Rostock, Germany}

\author[M. Vannacci]{Matteo Vannacci}
\address[M. Vannacci]{Dipartimento di Matematica e Informatica ``Ulisse Dini'',\newline
  \hspace*{\parindent}Universit\`a degli Studi di Firenze, Firenze, Italy}

\maketitle

\begin{Theo}\label{thm:main}
Let \(p\geq 5\), let \(N=\Nott(\Fp)\), and let \(x,y\) be independent
Haar-random elements of \(N\). Then
\[
  \Pr\bigl(\overline{\langle x,y\rangle}\text{ is open in }N\bigr)=1.
\]
\end{Theo}

We regard \(N\) as the group of continuous \(\Fp\)-automorphisms of
\(K=\Fp((t))\) that send \(t\) to \(t+O(t^2)\). Products are compositions of
automorphisms acting on series. For \(g\ne1\) set
\[
  D(g)=\ord(g(t)-t)-1,\qquad
  N_n=\{g\in N:D(g)\geq n\},
\]
with \(D(1)=+\infty\). For a subgroup \(H\), write \(I(H)\) for its set of
finite depths and \(R(H)\subseteq\Fp\) for the corresponding set of residues
modulo \(p\). We use \([g,h]=g^{-1}h^{-1}gh\). If \(g,h\) have depths \(i,j\)
and leading coefficients \(\alpha,\beta\), the coefficient of their
commutator at depth \(i+j\) is
\begin{equation}\label{eq:leading-bracket}
  (j-i)\alpha\beta,
\end{equation}
and all lower coefficients vanish. This follows by expanding the two
substitutions up to \(t^{i+j+1}\). In particular, \(i+j\in I(H)\) whenever
\(i,j\in I(H)\) have distinct residues.

\section{Depth sets of non-open subgroups}\label{sec:depth}

\begin{Prop}\label{prop:reduction}
There are countably many closed infinite-index subgroups \(C\leq N\) such that
every closed non-open \(H\leq N\) with \(|R(H)|\geq 3\) is contained in a
conjugate of one of them.
\end{Prop}

We use the subgroups \(A(d)\) and \(Q(r)\) from \cite[\S 3]{Ershov}.
For \(d>1\) prime to \(p\), set \(A(d)=t(1+t^d\Fp[[t^d]])\) in
substitution notation. These series form a closed subgroup by reducing
under composition in the variable \(t^d\), or by composing them in each finite
quotient and using compactness. Its depth set is \(d\mathbb Z_{>0}\).
For \(1\leq r\leq (p-1)/2\), let \(Q(r)\) consist of those \(g\in N\)
for which \(g(t^r)\) is of the form
\[
  \frac{a t^r+b}{c t^r+d},
  \qquad
  a,d\in 1+t^p\Fp[[t^p]],\quad
  b\in t^p\Fp[[t^p]],\quad c\in\Fp[[t^p]].
\]
The matrices involved form a subgroup of
\(\operatorname{GL}_2(\Fp[[t^p]])\) invariant under the action of \(N\) on
their coefficients. This gives closure under composition and inversion.
Each matrix determines a unique \(g(t)\in t(1+t\Fp[[t]])\) by taking a
principal-unit \(r\)-th root after division by \(t^r\). The root depends
continuously on the matrix, so \(Q(r)\) is compact.

In the expression for \(g(t^r)-t^r\), the numerator is
\((a-d)t^r+b-ct^{2r}\) and the denominator is a unit. The nonzero terms
of this numerator belong to three distinct residue classes of exponents.
It follows that
\begin{equation}\label{eq:q-depths}
  I(Q(r))=\{i\geq 1:i\bmod p\in\{0,r,-r\}\}.
\end{equation}
In fact, varying \(a-1\), \(b\), or \(c\) alone realizes every depth in
the corresponding residue class.

\subsection*{Comparison with a subgroup of prescribed depths}

We give the coefficient comparison used for both families. It adapts the
argument of \cite[\S 4]{Ershov} to containment of depth sets. Suppose
\(I(H)\subseteq I(C)\) for a closed subgroup \(C\leq N\). For each conjugate
of \(H\), consider the largest shift \(m\) such that
\begin{equation}\label{eq:approximation}
  h\in C N_{D(h)+m}\qquad(h\in H\setminus\{1\}).
\end{equation}
The shift is at least \(1\) because the leading coefficients can be
matched in \(C\), using \(N_i/N_{i+1}\cong(\Fp,+)\).
If the shifts are unbounded over the conjugates, compactness of \(N\) and
closedness of \(C\) give a conjugate contained in \(C\). Otherwise, choose
a conjugate at which \(m\) is maximal.

For \(i\in I(H)\), choose \(h\) of depth \(i\) and write \(h=c u\) as in
\eqref{eq:approximation}. When \(i+m\in I(C)\), the coefficient of \(u\)
at depth \(i+m\) can be cancelled by changing \(c\). Set \(\lambda(i)=0\)
in that case. When \(i+m\notin I(C)\), let \(\lambda(i)\) be the ratio of
this error coefficient to the leading coefficient of \(h\). The error
coefficient is independent of \(c\), since two approximants in \(C\)
cannot differ for the first time at depth \(i+m\). If two elements have
the same leading coefficient at depth \(i\), their quotient has depth
greater than \(i\) and can be approximated in \(C\) to depth at least
\(i+m+1\). Comparing the approximants to the quotient shows that their
error coefficients agree. Taking powers with exponents in
\(\{1,\ldots,p-1\}\) scales the leading and error coefficients together. This gives a
well-defined function \(\lambda\) on \(I(H)\).

For \(i,j\in I(H)\) with \(i+j+m\notin I(C)\), comparison of the commutators
with the commutators of their approximants in \(C\) gives
\begin{equation}\label{eq:comparison}
  (j-i)\bigl(\lambda(i+j)-\lambda(i)-\lambda(j)\bigr)
  =m\bigl(\lambda(j)-\lambda(i)\bigr).
\end{equation}
Indeed, after division by the product of the two leading coefficients,
the contributions at depth \(i+j+m\) from the two errors are
\((j-i-m)\lambda(i)\) and \((j-i+m)\lambda(j)\), by
\eqref{eq:leading-bracket}. If \(i\equiv j\pmod p\), the commutator has
depth greater than \(i+j\), so its error at depth \(i+j+m\) must vanish.
In this case the term involving \(\lambda(i+j)\) is interpreted as zero.
Conjugating by an element of \(N_m\) with coefficient \(c_0\) at depth
\(m\) changes \(\lambda(i)\) by \(c_0(m-i)\) at each index with
\(i+m\notin I(C)\). Such a conjugation preserves the approximation
\eqref{eq:approximation}. In particular, if this change makes
\(\lambda\) identically zero, it contradicts maximality of \(m\).

\subsection*{The case of all residue classes}

Suppose \(R(H)=\Fp\). Write \(I=I(H)\), put \(I_0=I\cap p\mathbb Z\), and
let \(d_0=\gcd(I_0)\). For \(s\in\Fp^\times\), all depths of residue \(s\)
have a single class \(c(s)\) modulo \(d_0\), since adding a fixed depth
of residue \(-s\) gives a depth in \(I_0\). Moreover, \(I\) contains all
sufficiently large integers in the class \(c(s)\). To see this, choose a
finite subset of \(I_0\) with gcd \(d_0\). Its additive semigroup contains
all sufficiently large multiples of \(d_0\). After division by \(d_0\),
the semigroup meets every residue class modulo any one of its generators,
since its image there is a subgroup and the normalized generators have
gcd \(1\). Adding that generator to one representative of each class
gives the claim about sufficiently large multiples. These sums can be
added to a depth of residue \(s\) by successive uses of
\eqref{eq:leading-bracket}.
Adding a fixed depth of residue \(s\) to the sufficiently large depths
of residue \(-s\) gives all sufficiently large multiples of \(d_0\) in
\(I_0\).

Set \(c(0)=0\). The commutator rule makes \(c\) additive on distinct
residues. For \(s\ne0\), choose \(u\notin\{0,s,-s\}\). Applying the same
rule to \(s+u\) and \(s-u\) gives \(c(2s)=2c(s)\). Thus \(c\) is a
homomorphism into \(\mathbb Z/d_0\mathbb Z\). Reduction modulo \(p\) maps
its image isomorphically to \(\Fp\), so \(d=d_0/p\) is prime to \(p\).
The image of \(c\) consists of the multiples of \(d\) modulo \(d_0\).
Consequently \(I\subseteq d\mathbb Z_{>0}\) and \(I\) contains all
sufficiently large multiples of \(d\).

If \(d=1\), choose \(n\) so that every depth \(i\geq n\) lies in \(I\).
Given \(g\in N_n\), multiply successively by elements of \(H\cap N_i\)
to cancel the coefficient at depth \(i\). This expresses \(g\) as a limit
of products in \(H\), so \(N_n\subseteq H\). If \(d>1\),
compare with \(C=A(d)\). When \(d\mid m\), all \(\lambda(i)\) vanish.
Otherwise \eqref{eq:comparison} holds for every \(i,j\in I\).
If \(p\nmid m\), comparing equal residues shows that \(\lambda(i)\)
depends only on \(i\bmod p\). Conjugation can make it zero on residue
\(0\), and comparing residues \(0\) and \(s\ne0\) then makes it zero on
every class.

If \(p\mid m\), equation \eqref{eq:comparison} makes \(\lambda\) additive
on pairs of distinct residues. It is additive on the entire tail of
multiples of \(d\) in \(I\). Indeed, for large \(i,j\) of equal residue
\(s\), choose a large \(k\in I\) of residue outside \(\{0,s,2s\}\).
Compare \((i+j)+k\) with \(i+(j+k)\) using additivity on distinct residues.
An additive function on a tail of \(d\mathbb Z_{>0}\) has the form
\(\lambda(i)=c_1 i/d\). This follows by comparing
\(\lambda(d(u+1)+dv)\) with \(\lambda(du+d(v+1))\) for large \(u,v\),
which makes the first difference constant, and then using additivity.
Adding a sufficiently large depth of distinct residue extends this
formula to every \(i\in I\). Since \(p\mid m\) and \(p\nmid d\), a
conjugation of depth \(m\) cancels \(c_1 i/d\) simultaneously for all
\(i\). We conclude that \(H\) lies in a conjugate of \(A(d)\).

\subsection*{The case of three residue classes}

If \(R(H)\) contains two distinct nonzero residues that are not
opposites, rescale one to \(1\) and write the other as
\(s\in\{2,\ldots,p-2\}\). Repeated addition of \(1\) from \(s\) reaches
\(-1\), and repeated addition of \(-1\) from \(s\) supplies the remaining
classes. Thus \(R(H)=\Fp\) in this case. With at least three residues
and \(R(H)\ne\Fp\), we have \(R(H)=\{0,r,-r\}\). Choose depths \(a,b\)
of opposite nonzero residues. By \eqref{eq:leading-bracket},
\[
  a+b,\qquad 2a+b,\qquad 2(a+b)
\]
are depths. In particular \(I_0\) contains \(d_1,2d_1\) for
\(d_1=a+b\).

Compare \(H\) with \(C=Q(r)\). If \(m\equiv0\pmod p\) all errors vanish.
If \(m\equiv\pm r\), \(\lambda\) is zero on residue \(0\) by
\eqref{eq:q-depths}. For the other nonzero residues of \(m\),
\eqref{eq:comparison} with \(i,j\equiv0\) makes \(\lambda\) constant on
that class, and conjugation makes that constant zero.

Take \(s\in\{r,-r\}\). If \(s+m\in\{0,r,-r\}\), \(\lambda\) is zero
on class \(s\). If both \(s+m\) and \(2s+m\) lie outside this set,
\eqref{eq:comparison} with \(i,j\equiv s\) makes \(\lambda\) constant
on class \(s\), and comparison with a depth of residue \(0\) makes
that constant zero. The remaining case is \(m\equiv-3s\). In this
case, \eqref{eq:comparison} gives
\[
  \lambda(j+i)=-2\lambda(j)
  \qquad(j\equiv s,\ i\in I_0).
\]
Using \(i=d_1\) twice gives \(\lambda(j+2d_1)=4\lambda(j)\), whereas
using \(i=2d_1\) gives \(\lambda(j+2d_1)=-2\lambda(j)\). Since
\(p\geq5\), this forces \(\lambda(j)=0\). Thus every error can be
cancelled, proving containment in a conjugate of \(Q(r)\).

Both families are closed and of infinite index by their depth sets.
They prove Proposition~\ref{prop:reduction}.

\section{Derivations obtained from high powers}\label{sec:limits}

\begin{Prop}\label{prop:random}
Fix an infinite-order element \(x\in N\). For Haar-almost every \(y\in N\),
the set \(R(\overline{\langle x,y\rangle})\) has at least three elements.
\end{Prop}

Let \(F=K^p=\Fp((t^p))\), let \(\dd=d/dt\), and write
\(\mathfrak W=K\dd\) for the \(F\)-Lie algebra of \(F\)-derivations of
\(K\). The depth of a nonzero \(U=f\dd\) is \(D(U)=\ord(f)-1\).
Multiplication by an element of \(F^\times\) preserves the depth residue.

Fix \(x\) as in the proposition. Along a subsequence
\(\sigma_k=x^{p^{j_k}}\), the depths \(n_k=D(\sigma_k)\) tend to infinity
and converge in \(\mathbb Z_p\) to a limit \(\beta\).
Let \(r_0\in\{0,\ldots,p-1\}\) represent \(\beta\bmod p\) and set
\(e_k=n_k-r_0\). Discarding finitely many terms gives \(p\mid e_k\).
Along a further subsequence,
\[
  t^{-e_k}\bigl(\sigma_k(t)-t\bigr)\longrightarrow f(t)
\]
for some \(f\) with \(\ord(f)=r_0+1\), by compactness of the set of such
series. Write \(V=f\dd\) and \(\gamma=\beta-r_0\in p\mathbb Z_p\).
The normalized displacement of \(y\sigma_k y^{-1}\) tends to the
coefficient of the derivation
\begin{equation}\label{eq:rho}
  W=\rho_\gamma(y)V
    =\left(\frac{y(t)}{t}\right)^\gamma
      \frac{f(y(t))}{y'(t)}\dd .
\end{equation}
In fact, the first-order term of \(y\sigma_k y^{-1}\) on \(t\) is
\(y(t)^{e_k}f_k(y(t))/y'(t)\), where
\(f_k=t^{-e_k}(\sigma_k(t)-t)\). Dividing by \(t^{e_k}\) and taking
the limit gives \eqref{eq:rho}. The exponent is defined by the
convergent binomial series. The chain rule and the identity
\((y(t)/t)^\gamma(h(y(t))/y(t))^\gamma=(h(y(t))/t)^\gamma\)
show that \(\rho_\gamma\) is an action.

\begin{Lem}\label{lem:lift}
If \(P\) is a homogeneous Lie polynomial over \(\Fp\) and \(P(V,W)\ne0\),
then \(D(P(V,W))\bmod p\) belongs to \(R(\overline{\langle x,y\rangle})\).
\end{Lem}

\begin{proof}
For a substitution with displacement \(t^e u(t)\), with \(u\in
t\Fp[[t]]\), its substitution operator minus the identity has first-order
term \(t^e u\dd\). The remainder raises \(t\)-adic order by at least
\(2e\), by Taylor expansion of a Laurent series. When \(p\mid e\),
derivations commute with multiplication by \(t^e\). Hence taking the
commutator of two operators with first-order terms \(t^{ae}U\) and
\(t^{be}Z\) gives first-order term \(t^{(a+b)e}[U,Z]\), modulo
operators raising order by at least \((a+b+1)e\). Products and
integer powers realize sums and \(\Fp\)-scalar multiples at a common
degree. Inducting on the polynomial \(P\) of degree \(d\), evaluated
on the two substitutions \(\sigma_k\) and \(y\sigma_k y^{-1}\), gives
a word in these elements whose displacement divided by \(t^{de_k}\)
converges to \(P(V,W)(t)\). Since this limit is nonzero, the word
eventually has depth \(de_k+D(P(V,W))\). This proves the lemma.
\end{proof}

\section{Generic properties of the second derivation}\label{sec:generic}

Haar measure on \(N\) is the measure of independent uniform coefficients
of \(y(t)-t\), since fixing the first coefficients specifies a coset of
a depth subgroup. Thus, writing \(K\) in the \(F\)-basis
\(1,t,\ldots,t^{p-1}\), the parameter \(y(t)-t\) varies in a compact
open polydisc with normalized additive Haar measure. The coefficient
in \eqref{eq:rho} is given by a convergent power series on the entire
polydisc. This follows by Taylor expansion of \(f(t+(y(t)-t))\)
and the uniform convergence of the geometric and binomial expansions
for \(1/y'(t)\) and \((y(t)/t)^\gamma\). We use two standard local
analytic facts. A nonzero convergent power series on a compact polydisc
has a Haar-null zero set, by the one-variable Strassmann theorem and
Fubini. A map of full differential rank onto \(F^m\) pulls back Haar-null
sets to Haar-null sets locally. For the latter, append coordinate
functions to make the Jacobian invertible and apply the local inverse
function theorem and Fubini.

\subsection*{Scalars obtained by iterated brackets}

For \(U=u\dd\ne0\), define \(\kappa(U)\in F\) by \(U^p=\kappa(U)U\),
where the \(p\)-th power is iteration as an operator. Indeed \(U^p\)
is a derivation and commutes with \(U\), whose kernel in \(K\) is \(F\).
Set \(\kappa(0)=0\). If \(\ell:K\to F\) projects onto the \(t^{p-1}\)
coordinate, then
\begin{equation}\label{eq:kappa}
  \kappa(u\dd)=\ell(u^{p-1}).
\end{equation}
To verify this identity, take the \(F\)-linear trace of \(U^{p-1}\).
If \(\kappa(U)\ne0\), this operator is multiplication by
\(\kappa(U)\) on \(\im U\) and zero on \(\ker U\), so its trace is
\(-\kappa(U)\). If \(\kappa(U)=0\), the same trace is zero by
nilpotence. On expanding \(U^{p-1}\) in powers of \(\dd\), the top
term is \(u^{p-1}\dd^{p-1}\). For \(0\leq j<p-1\), the operator
\(a\dd^j\) has trace zero, since its diagonal sum in the basis
\(1,t,\ldots,t^{p-1}\) is the \(t^j\)-coordinate of \(a\) multiplied
by the sum of a polynomial of degree \(j\) over \(\Fp\). For \(j=p-1\)
the trace is \(-\ell(a)\). This proves \eqref{eq:kappa}.

Choose distinct \(a_0,a_1,a_2\in\Fp^\times\), and set
\[
  A_i=W+a_iV,\qquad h_i=\kappa(A_i),\qquad \xi=[V,W].
\]

\begin{Lem}\label{lem:dense}
For Haar-almost every \(y\), one has \(h_0\ne0\) and
\(\Fp(h_1/h_0,h_2/h_0)\) is dense in \(F\).
\end{Lem}

\begin{proof}
First \(W\notin FV\) almost surely. The stabilizer of \(FV\) under
ordinary conjugation is closed, since \(FV\) is closed and the action
is semilinear over \(F\). For arbitrarily large \(m\) with residue
different from \(0\) and \(D(V)\), conjugation by an element of depth
\(m\) changes \(V\) by a derivation of depth \(D(V)+m\). Indeed the
leading term of \(\operatorname{Ad}(g)V-V\) for such \(g\) is the
commutator term of the leading vector fields. Its residue is different
from \(D(V)\), so the stabilizer contains no \(N_n\). It is therefore
Haar-null. The twist in \eqref{eq:rho} is a scalar in \(F^\times\)
and preserves the line condition.

At a point with \(W=g\dd\notin FV\), put \(q=f/g\).
Translate a small identity chart to \(y\), acting on \(W\) by
\(\rho_\gamma\). In the direction \(t\mapsto t+\varepsilon z(t)\)
with \(\varepsilon\in F\), the first-order change of \(g\) is
\(g'z-gz'\). The twist has zero differential because
\(\gamma\in p\mathbb Z_p\). Taking \(z=gs\), the differential of \(h_i\)
is, by \eqref{eq:kappa},
\[
  s\longmapsto g^p\,\ell\bigl((1+a_i q)^{p-2}s'\bigr).
\]
The derivatives \(s'\) range over \(\ker\ell\). Under the nondegenerate
pairing \((u,v)\mapsto\ell(uv)\), the annihilator of \(\ker\ell\) is
\(F\). Since \(q\notin F\), the powers \(1,q,\ldots,q^{p-1}\) form
an \(F\)-basis of \(K\). The three polynomials \((1+a_iq)^{p-2}\)
are independent modulo \(F\). The coefficients of \(q,q^2,q^3\)
give an invertible Vandermonde minor because \(p\geq5\) and the
\(a_i\) are distinct and nonzero. Thus the map to \((h_0,h_1,h_2)\)
has rank three. The translated charts preserve Haar measure on \(N\).
The submersion property gives \(h_0\ne0\) almost surely and absolute
continuity of the joint law of \((h_1/h_0,h_2/h_0)\) on \(F^2\).

Almost every pair \((b,c)\in F^2\) for additive Haar measure generates
a dense subfield over \(\Fp\). To see this, \(F^p\) has measure zero,
so take \(b\notin F^p\). By keeping \(b\), inverting it, or subtracting
its residue as appropriate, obtain \(u\in\Fp(b)\) of positive
valuation with \(u\notin F^p\). Let \(E=\Fp((u))\). Then \(F/E\) is
finite, since for \(F=\Fp((s))\) and \(e=\operatorname{ord}_s(u)\),
the elements \(1,s,\ldots,s^{e-1}\) form an \(E\)-basis by successive
cancellation in the \(s\)-adic valuation. It is separable since
\(E F^p=F\). As a finite separable extension it has finitely many
intermediate fields. Each proper intermediate field is a proper
\(E\)-linear subspace of \(F\), and so has additive Haar measure zero.
For almost every \(c\), the closure of \(\Fp(b,c)\) contains \(E\)
and is contained in no proper intermediate field, hence equals \(F\).
Applying this to the two ratios proves the lemma.
\end{proof}

\subsection*{Three independent brackets of degree four}

\begin{Lem}\label{lem:independence}
For Haar-almost every \(y\), the vectors
\[
  Z_1=[V,[V,\xi]],\qquad
  Z_2=[W,[V,\xi]],\qquad
  Z_3=[W,[W,\xi]]
\]
are linearly independent over \(F\).
\end{Lem}

\begin{proof}
In the outer brackets replace \(W\) by \(W-V\). This gives an invertible
triangular change among the three vectors, because
\([V,[W,\xi]]-[W,[V,\xi]]=[\xi,\xi]=0\). Near the identity,
\(y(t)=t+\varepsilon z(t)\) with \(\varepsilon\in F\) gives
\[
  W-V=\varepsilon qV+O(\varepsilon^2),
  \qquad q=-V(z/f).
\]
Thus \(q\) can range over \(\im V\). Write \(\delta=V\) as an operator
on \(K\). After removing the respective factors
\(\varepsilon,\varepsilon^2,\varepsilon^3\) and the common derivation
factor \(V\), the leading terms of the modified vectors are
\begin{equation}\label{eq:test-vectors}
  \delta^3q,\qquad
  q\delta^3q-(\delta q)(\delta^2q),\qquad
  q^2\delta^3q-2q(\delta q)(\delta^2q)+(\delta q)^3 .
\end{equation}
These formulas use \([aV,bV]=(a\delta b-b\delta a)V\).

We show that independence in \eqref{eq:test-vectors} is a nonzero
polynomial condition on \(q\in\im V\). For this purpose extend
scalars to an algebraic closure \(\overline F\), so
\(K\otimes_F\overline F\cong\overline F[T]/(T^p)\).
The derivation \(\delta\) is a unit multiple of \(d/dT\), and its
kernel consists of the scalars.

If \(\delta^p=0\), it has a single nilpotent Jordan block. A solution
of \(\delta T=1\), after subtracting its constant term, is a
coordinate for the truncated algebra, so we may use
\(\delta=d/dT\). Take \(q=T+T^3\), which is in \(\im\delta\) for
\(p\geq5\). The first two expressions in \eqref{eq:test-vectors} are
\(6\) and \(-12T^3\), and the third has \(T^2\)-coefficient \(3\).
They are independent.

If \(\delta^p\ne0\), rescale \(\delta\) to have \(\delta^p=\delta\).
This preserves the independence condition since each expression
in \eqref{eq:test-vectors} scales cubically. The derivation is
diagonalizable and its nonzero eigenvectors are units. In fact, a
vector of positive \(T\)-order has its order lowered by \(\delta\).
Each eigenspace has dimension at most one, since the ratio of two
eigenvectors of the same eigenvalue lies in the kernel. Thus all
eigenvalues in \(\Fp\) occur. Choose an eigenvector \(u\) for
eigenvalue \(1\) with constant term \(1\). Then \(T=u-1\) is a
coordinate and \(u^p=1\). Taking \(q=u+u^2\in\im\delta\) gives
\[
  u+8u^2,\qquad 3u^3,\qquad 2u^4+u^5
\]
in \eqref{eq:test-vectors}. These are independent, including for
\(p=5\), when \(u^5=1\).

It follows that some minor of the vectors in \eqref{eq:test-vectors}
is a nonzero polynomial on \(\im V\) over \(F\). Since \(F\) is
infinite, it is nonzero at some \(F\)-point \(q\). The expansion
along the resulting direction \(z\) shows that the corresponding
analytic minor of the modified vectors is nonzero as a function
of \(y\). Its zero set is Haar-null.
\end{proof}

\section{Proof of the probability-one assertion}\label{sec:conclusion}

\begin{proof}[Proof of Proposition~\ref{prop:random}]
Take \(y\) satisfying Lemmas~\ref{lem:dense} and~\ref{lem:independence},
and write \(b_i=h_i/h_0\) for \(i=1,2\). Since
\(\xi=[V,A_i]\), it belongs to \(\im(\ad A_i)\). The restricted
identity \((\ad A_i)^p=\ad(A_i^p)=h_i\ad A_i\) gives
\[
  (\ad A_i)^{p-1}\xi=h_i\xi .
\]
For a polynomial \(S\in\Fp[X,Y]\) of total degree at most \(M\), the
vector \(h_0^M S(b_1,b_2)\xi\) is therefore the value of a homogeneous
Lie polynomial of degree \(2+(p-1)M\) in \(V,W\). For the monomial
\(X^iY^j\), apply the three operators \((\ad A_l)^{p-1}\) respectively
\(M-i-j,i,j\) times. They act by the indicated scalars on \(F\xi\).

Consider a nonzero linear combination of \(Z_1,Z_2,Z_3\) over
\(\Fp(b_1,b_2)\). Clear a common denominator and choose \(M\) at
least the degrees of the resulting numerator polynomials. Using the
preceding construction and the two outer brackets defining each
\(Z_i\), we obtain, up to a common nonzero scalar in \(F\), this
linear combination as the value of a homogeneous Lie polynomial
of degree \(4+(p-1)M\). By Lemma~\ref{lem:lift}, its depth residue
belongs to \(R(\overline{\langle x,y\rangle})\). Density of
\(\Fp(b_1,b_2)\) in \(F\) gives the same conclusion for each nonzero
vector in \(FZ_1+FZ_2+FZ_3\), since depth is locally constant on
nonzero vectors.

A three-dimensional \(F\)-subspace of \(K\dd\) has at least three
depth residues. Indeed, if it had only two, projection onto the two
corresponding coordinates of its coefficients in the basis
\(1,t,\ldots,t^{p-1}\) would be injective. This is impossible by
dimension. The proposition follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Almost every \(x\in N\) has infinite order, for instance by
Szegedy's random-freeness theorem \cite{Szegedy}. The depth-residue
event in Proposition~\ref{prop:random} is measurable. A depth
occurring in the closure of the subgroup generated by \(x,y\) also
occurs on a word in \(x,y\), since the individual depth layers are
open and closed. Fubini now gives
\(|R(\overline{\langle x,y\rangle})|\geq3\) almost surely.

For a fixed closed infinite-index subgroup \(C\) of \(N\), let \(C_n\)
be its image in \(G_n=N/N_n\). The number of conjugates of \(C_n\)
is at most \([G_n:C_n]\). Thus the proportion of pairs in \(G_n^2\)
that lie in a common conjugate of \(C_n\) is at most
\[
  \frac{[G_n:C_n]|C_n|^2}{|G_n|^2}
  =\frac{|C_n|}{|G_n|}\longrightarrow0 .
\]
It follows that the pairs in \(N^2\) lying in a common conjugate of
\(C\) form a null set. Proposition~\ref{prop:reduction} reduces
non-open subgroups with at least three depth residues to countably
many such \(C\). This proves the theorem.
\end{proof}

\end{document}